\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{placeins}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{navy}{HTML}{123D62}
\usepackage[colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy]{hyperref}

\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}

\newcommand{\R}{\mathbb{R}}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\rank}{rank}

\title{How Many Observations per Group Determine a Mixture?}
\author{Ryan Saklad}
\date{}
\hypersetup{pdftitle={How Many Observations per Group Determine a Mixture?},
            pdfauthor={Ryan Saklad}}

\begin{document}
\maketitle

\begin{abstract}
A group consists of $N$ independent draws from one randomly chosen component of a mixture. The mixture has $s$ distinct components of positive weight, and every $k$ of them are linearly independent as signed measures, $2\le k\le s$. Put $q=k-1$. Vandermeulen and Saitenmacher proved that $\lceil(2s-1)/q\rceil$ is the least $N$ for which the group law always excludes every other mixture with at most $s$ components. We prove that $2\lceil s/q\rceil$ is the least $N$ for which it always excludes every other mixture, finite or infinite. Sufficiency follows from known results on tensor powers. For necessity at odd $N$, a polynomial normalization controls the signs in a finite difference. For $N\ge4$, some such mixture shares its group law with a different mixture of exactly $b$ components if and only if $\min\{s,b\}\ge\lfloor N/2\rfloor q+1$ and $s+b\ge Nq+2$. At the smallest $s$ for which this happens we characterize the mixtures that share their group law with another one. We also treat $N\le3$, bounds on $b$ and a prescribed dimension of the span.
\end{abstract}

\section{Three flips or four?}

Half the coins in a box have probability $\frac14$ of heads and half have probability $\frac34$. In a second box three quarters of the coins are fair, an eighth always show tails and an eighth always show heads. Draw a coin, flip it three times, replace it and repeat. The two boxes give exactly the same observations in law. The probabilities of three heads and of exactly two heads are, respectively,
\[
 \tfrac12\bigl(\tfrac1{64}+\tfrac{27}{64}\bigr)
   =\tfrac7{32}=\tfrac18+\tfrac34\cdot\tfrac18,
 \qquad
 \tfrac12\bigl(\tfrac9{64}+\tfrac{27}{64}\bigr)
   =\tfrac9{32}=\tfrac34\cdot\tfrac38 ,
\]
with the first box on the left and the second on the right. Symmetry gives the other two probabilities, and all orders with a given number of heads are equally likely.

Four heads in four flips have probabilities $41/256$ and $44/256$. In fact four flips distinguish the first box from \emph{every} other distribution of biases. Write $p$ for the bias of the coin drawn. The law of four flips gives the means of $p^j$ for $j\le4$, by considering $j$ heads in the first $j$ flips. The mean of $(p-\tfrac14)^2(p-\tfrac34)^2$ is zero for the first box. Hence any matching box uses only those two biases, and the mean of $p$ fixes their proportions.

The answer changes if we know that there are at most two biases. Three flips then suffice \cite[Theorem~4.5]{VSc}. In the terminology of
Vandermeulen and Scott \cite[Definitions 3.2--3.3]{VSc} and Vandermeulen and Saitenmacher \cite[Definitions 1--2]{VS}, the first box is \emph{3-identifiable} and fails to be \emph{3-determined}. Identifiability compares a mixture only with those that have at most as many components. Determination, the subject of this paper, compares it with all others. The distinction matters when the number of components itself has to be inferred.

\paragraph{The model.}
Let $P_1,\ldots,P_s$ be distinct probability measures on a measurable space $(\Omega,\mathcal F)$ and let $w_1,\ldots,w_s$ be positive weights of sum one. A group consists of $N\ge1$ independent observations from a single $P_i$, chosen with probability $w_i$. We write $\Lambda_0=\sum_i w_i\delta_{P_i}$ for this finite mixture. More generally a \emph{mixing law} $\Lambda$ is a probability measure on the probability measures on $\Omega$, with the $\sigma$-field generated by $P\mapsto P(A)$ for $A\in\mathcal F$. The group law is
\[
                 G_N(\Lambda)=\int P^{\otimes N}\,d\Lambda(P).
\]
Here $P^{\otimes N}$ denotes a product measure. The integrand evaluated on an event is measurable, first on rectangles and then by the monotone class theorem. On a finite alphabet, $G_N(\Lambda_0)=\sum_i w_i P_i^{\otimes N}$ is a symmetric tensor, a positive combination of tensor powers of probability vectors.

A \emph{rival} is a different mixing law that \emph{agrees at size $N$}, meaning that it has the same $G_N$ and hence the same group laws at all smaller sizes. A mixture with $s$ components is \emph{$N$-identifiable} if there is no rival with at most $s$ components. The cited papers call it \emph{$N$-determined} if it has no finite rival, whatever the rival's size. Using the evaluation $\sigma$-field gives the same comparison of finite mixtures as the power set in \cite[Section~II.A]{VS}. Indeed, finitely many evaluations separate all the points in the union of two finite component sets and hence distinguish their weights. Here we allow arbitrary mixing laws as rivals for determination. We prove in Section~\ref{sec:enough} that for a finite target the two versions of determination agree at every $N\ge2$. Infinite rivals do occur. For example, equal weights on biases $(1\pm1/\sqrt3)/2$ give the first three moments $1/2,1/3,1/4$ of the uniform law on $[0,1]$ \cite[Remark~1.11]{Newman}.

A family of vectors is \emph{$k$-independent} if every subfamily of at most $k$ vectors is linearly independent. For at least $k$ vectors this is Definition~3 of \cite{VS}, or Kruskal rank at least $k$ \cite[arXiv version, p.~19]{AMR}. We apply the term to a mixture when its components have this property as real signed measures. Distinct probability measures are automatically $2$-independent. On $k$ outcomes almost every choice of $s$ probability vectors is $k$-independent, since each relevant determinant is a nonzero polynomial on the product of the simplices.

\paragraph{Two thresholds.}
Write $q=k-1$. For $s\ge k\ge2$, the least group size guaranteeing identifiability for every $k$-independent mixture with $s$ components is $\lceil(2s-1)/q\rceil$ \cite[Theorems 2 and 4]{VS}. This number is at least three, and its sufficiency is the case of equal factors in Kruskal's theorem \cite[Theorem~1]{LP}. For mixtures, the case $N=3$ with the condition $3k\ge2s+2$ is discussed in \cite[arXiv version, p.~19]{AMR}, and Bhaskara, Charikar and Vijayaraghavan \cite[Corollary~5.4]{BCV} give a robust version for discrete distributions when $qN\ge2s$. For determination, Vandermeulen and Saitenmacher \cite[Theorems 3 and 5]{VS} prove sufficiency for even $N$ with $2s-2\le q(N-1)$, and give counterexamples if $2s>qN$. They single out $s=6$, $k=4$, $N=4$ in \cite[Section~IV.B]{VS}. Four observations suffice in that case.

\begin{thm}\label{thm:threshold}
Let $s\ge k\ge2$ and $h=\lceil s/(k-1)\rceil$.
\begin{enumerate}
\item[\textup{(a)}] On any measurable space, groups of size $2h$ determine every $k$-independent mixture with $s$ components.
\item[\textup{(b)}] Suppose the space carries $k$ linearly independent probability measures. At size $N=2h-1$, some mixture with $s$ components has a rival with $N(k-1)+2-s$ components. The two sets of components are disjoint and their union is $k$-independent.
\end{enumerate}
Thus on such a space the least group size guaranteeing determination is $2\lceil s/(k-1)\rceil$.
\end{thm}

\paragraph{What the bounds decide.}
Call a size a failure if some mixture in the class has a rival. On a space carrying $k$ linearly independent probability measures, Theorem~\ref{thm:threshold} gives failure exactly when $s>\lfloor N/2\rfloor q$. Thus $2t$ and $2t+1$ give the same uniform guarantee. The condition $2s>qN$ of \cite{VS} finds every even failure. For $N=2t+1\ge3$ it misses precisely
\begin{equation}\label{eq:range}
                     tq<s\le (t+\tfrac12)q .
\end{equation}
This interval contains admissible integers exactly when $k\ge3$. Vandermeulen and Saitenmacher \cite[Section~IV.B]{VS} note that their sufficient inequality fails at $N=3$ and ask whether it might hold at larger odd sizes. For every $N=2t+1\ge5$ and $k\ge3$, the choice $s=tq+1$ satisfies that inequality with equality, yet a rival with $(t+1)q+1$ components exists. At even sizes the published bounds agree for $k\le3$. For $k\ge4$ the sufficient size improves, for instance, whenever $s$ is a multiple of $q$. Then $s=hq$ and $2s-2>q(2h-1)$. Table~\ref{tab:known} illustrates both effects when each observation is an answer to a question with five choices. At $s=9$ five observations can fail. At $s=8$ both four and five suffice.

\begin{table}[!htb]
\centering
\begin{tabular}{lcccccccc}
\toprule
number of components $s$ & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\
\midrule
largest failure given by \cite[Theorem~5]{VS} & 2 & 2 & 3 & 3 & 4 & 4 & 5 & 5\\
least sufficient size by \cite[Theorem~3]{VS} & 4 & 4 & 4 & 6 & 6 & 6 & 6 & 8\\
sizes undecided by these bounds & 3 & 3 & -- & 4, 5 & 5 & 5 & -- & 6, 7\\
least sufficient size (Theorem~\ref{thm:threshold}) & 4 & 4 & 4 & 4 & 6 & 6 & 6 & 6\\
\bottomrule
\end{tabular}
\caption{Group sizes for $5$-independent mixtures against competitors with any finite number of components. The last row also applies to arbitrary mixing laws.}\label{tab:known}
\end{table}

\paragraph{Why the threshold is even.}
As for the coins, a polynomial of degree $h$ that vanishes on the components has mean square zero under any law matching $2h$ observations. Known tensor results imply that enough such polynomials exist to isolate the components under the bound $s\le hq$. We give a short proof of this implication and its application to mixtures. The formula gives $2s$ for $k=2$ and $4$ for $k=s$, recovering the sufficient sizes of \cite[Theorems 4.3--4.6]{VSc}. On Polish spaces, Newman \cite[Definition~1.3 and Theorem~1.9]{Newman} extends the four-observation result to a random component $P$ with a completeness condition. In the case where the parameter is $P$ itself, this means that $\int g(P)P\,d\Lambda(P)=0$ for square-integrable $g$ forces $g=0$ almost surely. See also \cite[Proposition~A.16]{BYL}. For finite targets on Polish spaces, \cite[Proposition~A.4(b)]{Newman} and Lemma~\ref{lem:powers}(i) give determination at size $2\lceil(s-1)/q\rceil+2$. This is $2\lceil s/q\rceil$ when $q$ divides $s-1$ and two more otherwise.

To prove failure at the preceding odd size, Section~\ref{sec:pairs} constructs mixtures that agree by a finite difference identity. The point is to control \emph{how many} terms have each sign. At $N=3$ one can already obtain rivals in \eqref{eq:range} by putting the two boxes of coins on two of $k$ outcomes and adjoining the same further components to both, as in the proof of Theorem~\ref{thm:sizes}. Ercan \cite[pp.~23 and~29]{ErcanCubic} uses the same exchange of two terms for three in sums of cubes. At $N=5$ the first case of \eqref{eq:range} has $k=3$ and $s=5$. A rival then needs at least seven components. Table~\ref{tab:five} gives one.

\paragraph{What one more observation can buy.}
Theorem~\ref{thm:sizes} characterizes the possible numbers of components of a rival, including when the rival must satisfy its own independence condition. Corollary~\ref{cor:cap} gives the least group size for each bound $b$ on that number. For $k=3$ and $s=5$ the answer is $2$ for $b=1,2$, $4$ for $b=3,4$, $5$ for $b=5,6$ and $6$ for $b\ge7$. Thus a bound on the competitor can make an odd size decisive. For $b<s$ these sizes exclude only mixtures with fewer components than the target. At size four, for instance, two different mixtures of five components can still agree. Several of the inequalities behind these answers follow from Lovitz and Petrov \cite{LP}, as explained after the proof of Theorem~\ref{thm:sizes}. We prove the remaining case, construct positive mixtures for all allowed counts, and find the exception at $N=3$. We then describe the configurations attaining the least total number of components, quantify the improvement from knowing the dimension of their span, and test for a rival to a specified mixture at the first possible component count. On a finite alphabet even the mutual information between one observation and its component requires the full group size in the worst case.

\section{Why \texorpdfstring{$2h$}{2h} observations suffice}\label{sec:enough}

\paragraph{Reduction to finite rivals.}
At size $N\ge2$, any finite target with a rival has one with at most $\binom{N+d-1}{d-1}$ components, where $d$ is the dimension of the target span $V$. We adapt Newman's reduction on Polish spaces \cite[Lemma~A.6]{Newman}. On an arbitrary measurable space, equality of all evaluations almost surely need not give a single event of full measure on which they all agree. We work with equality in law.

Choose a basis $R_1,\ldots,R_d$ of $V$ among the target components. The maps $P\mapsto P(A)$ separate signed measures and hence span the dual of $V$ when restricted to it. Thus there are simple functions $h_i$ with $R_j(h_i)=\delta_{ij}$, where $P(h)=\int h\,dP$. Put
\[
             X(P)=(P(h_i))_{i=1}^d,\qquad Tx=\sum_i x_iR_i .
\]
Then $TX(P)=P$ on $V$. If $\Lambda$ agrees with the target, for each fixed $A\in\mathcal F$ we have
\[
                 \int \bigl(P(A)-(TX(P))(A)\bigr)^2\,d\Lambda(P)=0 .
\]
Indeed this square is the product of two simple-function evaluations, so its integral is determined by two observations.

Let $\lambda$ be the distribution of $X(P)$ under $\Lambda$. Each closed condition $(Tx)(A)\ge0$ and $(Tx)(\Omega)=1$ holds on the support of $\lambda$, since each holds almost surely. The support has full measure in $\R^d$. Thus $\lambda$ is carried by the compact set $C$ of $x$ for which $Tx$ is a probability measure. This set is closed by those conditions and bounded since $x_i=(Tx)(h_i)$ there. Define $TX(P)$ to be $R_1$ on the null event $X(P)\notin C$ when viewing it as a random probability measure. The residuals vanish simultaneously for any \emph{finite} list of events. Hence $P$ and $TX(P)$ have the same law on all evaluation cylinders, which generate our $\sigma$-field and are closed under finite intersections. Consequently $\Lambda=T_\#\lambda$, the image law under $T$.

On $C$, agreement is equivalent to equality of means of $F(x)=x^{\otimes N}$, whose entries consist of $D=\binom{N+d-1}{d-1}$ monomials up to repetition. Products of the $h_i$ give necessity, and expansion on measurable rectangles gives sufficiency. In particular we can use ordinary finite-dimensional tensors for all finite mixtures, taking coordinates in their joint span. Applying the total-mass functional in a tensor slot removes that slot from a power of a probability measure.

If $\Lambda$ is a rival, take a continuous $g$ on $C$ with strictly larger mean under $\lambda$ than under the target coordinate law. The product of squared distances from the target points works when $\lambda$ gives positive mass to their complement. Otherwise interpolate a function on the target points that detects a weight increase. The mean of $(F,g)$ lies in the convex hull of its compact range, which is compact by Carath\'eodory's theorem. Hence finitely many points with positive weights realize both means. If their $F$-vectors are dependent, choose a nonzero relation with coefficients $c_i$ oriented so that $\sum_i c_i g(x_i)\ge0$. Then $\sum_i c_i=0$ since $(\sum_j x_j)^N=1$ on $C$. Increase the weights along $c$ to the first zero and discard that term. Repeating leaves at most $D$ points with the same tensor mean and still larger $g$-mean. This gives the required finite rival. The number $D$ is the usual bound for extreme points of a set of measures defined by $D$ moments \cite[Corollary~11]{Pinelis}.

\paragraph{A case settled by two observations.}
Components are \emph{jointly irreducible} if $\sum_i a_iP_i$ being a probability measure forces every $a_i\ge0$ \cite[Definition~4.1]{VSc}. This implies linear independence, since a nonzero dependence could be added in any multiple to a representation of $P_1$. For a finite rival the coordinates in this basis would be nonnegative with sum one. Agreement at size two forces $\mathbb E[X_iX_j]=0$ for $i\ne j$. Thus $X$ is a coordinate vector almost surely and $\mathbb E[X_i]=w_i$ fixes its law. This proves determination against all mixing laws, extending the finite-rival argument of \cite[Theorem~4.7]{VSc} as in \cite[Corollary~A.3]{Newman}.

\paragraph{Tensor powers.}
Write $v^{\otimes n}$ for the $n$-fold tensor power of $v$. We work in the finite-dimensional span of the vectors in each argument.

\begin{lem}\label{lem:powers}
Let $v_1,\dots,v_a$ be a $k$-independent family of real vectors, with $k\ge2$ and $q=k-1$.
\begin{enumerate}
\item[\textup{(i)}] If $n\ge1$ and $a\le nq+1$, then $v_1^{\otimes n},\dots,v_a^{\otimes n}$ are linearly independent.
\item[\textup{(ii)}] If $h\ge2$, $a\le hq$, $z\ne0$, and $z^{\otimes h}$ is a linear combination of $v_1^{\otimes h},\dots,v_a^{\otimes h}$, then $z$ is a multiple of some $v_i$.
\end{enumerate}
\end{lem}

Part (i) follows from \cite[Lemma~4]{VS} on the finite-dimensional span, using independence of order $\min\{a,k\}$. For at least two factors, both conclusions follow from Lovitz and Petrov \cite[Corollaries~18--19]{LP} after complexification, since each subset of $m$ vectors spans at least $\min\{m,k\}$ dimensions in each factor. When the vectors span $k$ dimensions, see also Ha and Kye \cite[Proposition~3.1 and Theorem~3.2]{HK} after complexification, and Chen and \DJ okovi\'c \cite[Lemma~29]{CD} for (ii) with $h=2$. Ha and Kye also explain the implication for uniqueness of positive sums of projectors. For the related argument with sums of squares and interpolation for positive measures on compact Euclidean sets see \cite[Theorem~1.2(1)]{GHJV}. In projective dimension $q$ the separation in (ii) also follows from Treger's degree bound for generators of the vanishing ideal, as reported by Jung and Park \cite[arXiv version, p.~2]{JP}. We give the elementary argument for powers.

\begin{proof}
(i) Fix $i$ and divide the other vectors into $n$ sets of at most $q$ elements. For each set there is a linear functional that vanishes on the set and not at $v_i$, because $v_i$ and the set together are linearly independent. The product of these functionals, one for each tensor factor, vanishes at $v_j^{\otimes n}$ for $j\ne i$ and not at $v_i^{\otimes n}$. So $v_i^{\otimes n}$ has coefficient $0$ in every vanishing linear combination.

(ii) Omit the terms with coefficient $0$, so that $z^{\otimes h}=\sum_{i=1}^a\alpha_iv_i^{\otimes h}$ with all $\alpha_i\ne0$, and suppose that $a\ge2$. Separate the first tensor factor from the other $h-1$. Then $z^{\otimes h}$ becomes a matrix of rank $1$, and the right-hand side becomes $A\Delta C^{\top}$, where $A$ has the columns $v_i$, $C$ has the columns $v_i^{\otimes(h-1)}$, and $\Delta$ is an invertible diagonal matrix of order $a$. By assumption $\rank A\ge\min\{a,q+1\}$, and by (i) $\rank C\ge\min\{a,(h-1)q+1\}$. Sylvester's inequality gives
\[
\rank(A\Delta C^\top)\ \ge\ \min\{a,q+1\}+\min\{a,(h-1)q+1\}-a .
\]
If one of the minima is $a$, the right-hand side is the other minimum, which is at least $2$. Otherwise it is $hq+2-a\ge2$. This contradicts rank $1$. So $a=1$ and $z$ is a multiple of $v_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}(a)]
Take a finite competing mixture with the same group law, using the reduction above. Each linear functional $\varphi$ that vanishes on all $P_i^{\otimes h}$ has
\[
            \int \varphi(P^{\otimes h})^2\,d\Lambda(P)
               =\sum_i w_i\varphi(P_i^{\otimes h})^2=0 .
\]
The equality holds because $\varphi\otimes\varphi$ acts on the common tensor of order $2h$. Positivity forces $\varphi$ to vanish on the $h$-th power of each competing component. Hence each such power lies in the span of the target powers. Since $h\ge2$ and $s\le hq$, Lemma~\ref{lem:powers}(ii) makes each competing component proportional to a target component. Total mass fixes the factor at one. Agreement at size $h$ and Lemma~\ref{lem:powers}(i) now fix all weights.
\end{proof}

\section{How to control the two numbers of components}\label{sec:pairs}

For $N\ge1$ put
\[
        t=\lfloor N/2\rfloor,\qquad L=tq+1,\qquad M=Nq+2 .
\]
Then $M=2L$ at even sizes and $M=2L+q$ at odd sizes. We construct two mixtures that agree at size $N$, with $M$ components in total and any division of those components leaving at least $L$ on each side.

First take a basis $f=(f_1,\ldots,f_k)$ of the space of polynomials of degree at most $q$ with $f_1+\cdots+f_k=1$. The coordinates of $f(x)^{\otimes N}$ have degree at most $Nq$, so their finite difference of order $M-1=Nq+1$ vanishes. The signs alternate and give counts differing by at most one. This is Derksen's construction \cite[Proposition~7]{Derksen} up to a change of basis.

At odd sizes we can make the counts more unequal. Let the sum of the coordinates be a polynomial $B$ that vanishes at selected odd integers. Take a higher finite difference of $B f^{\otimes N}$. Those integers drop out. Dividing each remaining vector by its total mass $B(u)$ gives a multiplier $B(u)^{N+1}$ on its tensor power. Crucially, the exponent is even, so every surviving term keeps its sign. The identity also follows from \cite[Proposition~7]{Derksen} by adjoining a Vandermonde factor of dimension $\deg B+1$ and contracting it against $B$. We use this freedom to prescribe the two counts while keeping the components positive.

\begin{prop}\label{prop:pairs}
Let $N\ge1$, $k\ge2$, $L\le s\le M-L$, $e=|M-2s|$, $r=\max\{e-1,0\}$ and $K=M+r-1$. Let $D$ be a set of $r$ odd integers between $0$ and $K$, and put
\[
B(x)=\prod_{d\in D}(x-d),\qquad U=\{0,1,\dots,K\}\setminus D .
\]
Let $f=(f_1,\dots,f_k)$ be a basis of the space of real polynomials of degree at most $q$ such that $f_1+\dots+f_k=B$ and $f_j(u)/B(u)\ge0$ for all $j$ and all $u\in U$. For $u\in U$ let $P_u=f(u)/B(u)$, a probability vector on $k$ outcomes. Then every $k$ of the $M$ vectors $P_u$ are linearly independent, and
\begin{equation}\label{eq:relation}
\sum_{u\in U}(-1)^u\binom Ku B(u)^{N+1}\,P_u^{\otimes N}=0,\qquad B(u)^{N+1}>0 .
\end{equation}
So the $P_u$ with even $u$ and the $P_u$ with odd $u$, with weights proportional to $\binom KuB(u)^{N+1}$, are the components of two mixtures that agree at size $N$. They have $\max\{s,M-s\}$ and $\min\{s,M-s\}$ components, respectively. For every $D$ there is such an $f$ with rational coefficients and all $f_j(u)/B(u)>0$.
\end{prop}

\begin{proof}
\emph{Counting.} From $L\le s\le M-L$ we get $e\le M-2L$, which is $0$ for even $N$ and $q$ for odd $N$. So $r\le q$, and $B=1$ if $N$ is even. The number $M+e=2\max\{s,M-s\}$ is even. If $e=0$, then $K=M-1$ is odd and $\{0,\dots,K\}$ contains $M/2$ even integers. If $e\ge1$, then $K=M+e-2$ is even and $\{0,\dots,K\}$ contains $K/2+1=(M+e)/2$ even integers and $K/2$ odd ones. Since $e\le M$, we have $K/2\ge e-1=r$. In both cases $U$ has $K+1-r=M$ elements, of which $(M+e)/2=\max\{s,M-s\}$ are even.

\emph{Independence.} Let $u_1,\dots,u_k\in U$ be distinct and suppose that $\sum_ja_jf_j(u_i)=0$ for all $i$. The polynomial $\sum_ja_jf_j$ has degree at most $q$ and $q+1$ zeros. So it is $0$, and $a=0$ because the $f_j$ are linearly independent. Hence the vectors $f(u_i)$ are linearly independent, and so are their multiples $P_{u_i}$.

\emph{Agreement.} Every coordinate of $B(x)f(x)^{\otimes N}$ is a polynomial in $x$ of degree at most $r+Nq=K-1$, and $\sum_{u=0}^K(-1)^u\binom Kup(u)=0$ for every polynomial $p$ of degree less than $K$. The terms with $u\in D$ vanish because $B(u)=0$. For $u\in U$ we have $B(u)f(u)^{\otimes N}=B(u)^{N+1}P_u^{\otimes N}$. This proves the equation in \eqref{eq:relation}. The power $B(u)^{N+1}$ is positive because $N+1$ is even or $B=1$. Summing all coordinates in \eqref{eq:relation} shows that the absolute values of the coefficients have the same sum on the even and odd nodes, so after division by this total \eqref{eq:relation} says that the two mixtures agree.

\emph{Existence.} The polynomial $B$ has degree $r\le q$, so $B$ and the powers $x^j$ with $0\le j\le q$, $j\ne r$, form a basis of the polynomials of degree at most $q$. For $\varepsilon\ne0$ the $q$ polynomials $\frac1kB+\varepsilon x^j$, $j\ne r$, together with $\frac1kB-\varepsilon\sum_{j\ne r}x^j$ have the sum $B$, so they span $B$ and all $x^j$ with $j\ne r$ and form a basis too. If $\varepsilon>0$ is rational and small, the quotients by $B(u)$ are close to $\frac1k$ for all $u\in U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}(b)]
At $N=2h-1$ we have $L=(h-1)q+1\le s$ and $M-L=hq+1\ge s$. Proposition~\ref{prop:pairs} gives the desired mixtures on $k$ outcomes. For linearly independent probability measures $R_1,\ldots,R_k$ on $\Omega$, the injective linear map $p\mapsto\sum_j p_jR_j$ transfers them to $\Omega$. Its $N$-fold tensor power preserves the relation, so the new mixtures agree as well. They also agree at every smaller size by marginalization.
\end{proof}

\paragraph{Earlier constructions.}
With $B=1$, the smaller count is $\lfloor M/2\rfloor$. Adjoining common components if necessary gives counterexamples throughout $2s>Nq$, the range of \cite[Theorem~5]{VS}. The extra components can be chosen by continuing the polynomial construction at finitely many more nodes and choosing $\varepsilon$ small enough for all of them. For $k=2$ the range already suffices. The opening example has $N=3$, $K=4$ and $f(x)=(x/4,1-x/4)$. The even nodes have weights proportional to $1,6,1$, the odd nodes equal weights. For such coin mixtures see the alternating grid in \cite[Theorem~6.2]{RSS}, the interpolation weights in \cite[Lemma~2]{KV}, and the binomial weights in \cite{Arnal}.

For $k=3$ a circle gives examples, since an injective affine map places it inside the triangle of distributions on three outcomes. Any $2N+2$ of its points carry a relation with alternating signs \cite[Theorem~3.9]{HINST}, as in \cite[Theorem~4]{Reale} with $B=1+x^2$. Two different regular polygons in the circle with $s,b\ge N+1$ vertices and equal weights agree at size $N$, as in \cite[Theorem~14]{ErcanFixed} for $s=b=N+1$. For even $N$ these polygons attain all counts allowed by Theorem~\ref{thm:sizes}. For odd $N\ge5$ they miss exactly the pairs with $N$ components on one side and at least $N+2$ on the other.

\paragraph{Unequal numbers of signs.}
For $N\ge5$ odd and $s$ in \eqref{eq:range}, every finite rival needs at least two more components than the target, by Theorem~\ref{thm:sizes}. Alternating signs are then not enough. If both mixtures may have negative weights, the division is free. Lovitz and Petrov \cite[Section~7.1]{LP} put any $k+1$ or more terms of Derksen's relation on one side and the others on the other side. For positive weights the signs of the relation decide. At odd $N$ two neighboring terms have equal signs exactly when $B$ has an odd number of zeros between them. Brandenburg and P\'u\v{c}ek \cite[Theorem~2.2.3]{BP} use the signs of such a denominator to find the facets of polytopes with vertices on a rational curve. Here the denominator is the $N$-th power of a total mass of degree at most $q$, and the quotients $f(x)/B(x)$ must be probability vectors.

\paragraph{Five components against seven.}
Let $k=3$, $N=5$ and $s=5$. Then $M=12$, $e=2$, $r=1$ and $K=12$. Set $D=\{5\}$ and $\lambda=u-5=B(u)$. Take
\begin{equation}\label{eq:hyperbola}
P_\lambda=\Bigl(\frac13+\frac\lambda{30},\ \frac13+\frac1{6\lambda},\ \frac13-\frac\lambda{30}-\frac1{6\lambda}\Bigr),\qquad
w_\lambda=\binom{12}{\lambda+5}\lambda^6,
\end{equation}
for $\lambda=-5,\ldots,7$ with $\lambda\ne0$. The five even and seven odd values of $\lambda$ give Table~\ref{tab:five} and Figure~\ref{fig:hyperbola}. On each side $\sum_\lambda w_\lambda=1574912$, so the weights are $w_\lambda/1574912$. The coordinates of $\lambda P_\lambda$ are polynomials spanning all degrees through two. Thus $\lambda^6 P_\lambda^{\otimes5}=\lambda(\lambda P_\lambda)^{\otimes5}$ extends to a polynomial of degree at most eleven, zero at $\lambda=0$. Its twelfth finite difference vanishes, proving agreement.

Theorem~\ref{thm:threshold}(a) determines the first mixture at $N=6$. To quantify the difference, write $a=(1,0,-1)/30$ for the leading coefficient of $\lambda P_\lambda$ and $c=(0,1,-1)/6$ for its value at zero. The twelfth finite difference of $(\lambda P_\lambda)^{\otimes6}$ is $12!\,a^{\otimes6}$, including $-792\,c^{\otimes6}$ at the missing node. Thus the law for the seven components minus that for the five is $(12!\,a^{\otimes6}+792\,c^{\otimes6})/1574912$. Each power has $64$ nonzero entries of constant absolute value, and both are positive at their sole common nonzero entry. The total variation distance, half the sum of absolute differences, is
\[
                  \frac{32}{1574912}\left(\frac{12!}{30^6}+\frac{792}{6^6}\right)
                  \simeq 1.37\cdot10^{-5}.
\]

\begin{table}[!htb]
\centering
\begin{tabular}{rrl@{\qquad}rrl}
\toprule
$\lambda$ & weight${}\times1574912$ & component & $\lambda$ & weight${}\times1574912$ & component\\
\midrule
$-4$ & $49152$ & $(24,35,61)/120$ & $-5$ & $15625$ & $(25,45,80)/150$\\
$-2$ & $14080$ & $(16,15,29)/60$ & $-3$ & $48114$ & $(21,25,44)/90$\\
$2$ & $50688$ & $(24,25,11)/60$ & $-1$ & $495$ & $(9,5,16)/30$\\
$4$ & $901120$ & $(56,45,19)/120$ & $1$ & $924$ & $(11,15,4)/30$\\
$6$ & $559872$ & $(96,65,19)/180$ & $3$ & $360855$ & $(39,35,16)/90$\\
 & & & $5$ & $1031250$ & $(75,55,20)/150$\\
 & & & $7$ & $117649$ & $(119,75,16)/210$\\
\bottomrule
\end{tabular}
\caption{Two mixtures on three outcomes that give groups of five observations the same law. Every three of the twelve components are linearly independent.}\label{tab:five}
\end{table}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[scale=7.6]
\draw[gray] (0,0)--(1,0)--(0.5,0.8660)--cycle;
\node[below left] at (0,0) {3};
\node[below right] at (1,0) {1};
\node[above] at (0.5,0.8660) {2};
\draw[navy,domain=0.528:9.47,samples=120,smooth,variable=\t] plot ({1/3+\t/30+0.5*(1/3+1/(6*\t))},{0.8660*(1/3+1/(6*\t))});
\draw[navy,domain=-10:-0.5,samples=120,smooth,variable=\t] plot ({1/3+\t/30+0.5*(1/3+1/(6*\t))},{0.8660*(1/3+1/(6*\t))});
\foreach \t in {-5,-3,-1,1,3,5,7}
 \draw[navy,fill=white] ({1/3+\t/30+0.5*(1/3+1/(6*\t))},{0.8660*(1/3+1/(6*\t))}) circle[radius=0.0105];
\foreach \t in {-4,-2,2,4,6}
 \draw[navy,fill=navy] ({1/3+\t/30+0.5*(1/3+1/(6*\t))},{0.8660*(1/3+1/(6*\t))}) circle[radius=0.0105];
\end{tikzpicture}
\caption{The components of Table~\ref{tab:five} in the triangle of distributions on three outcomes. The five components of the first mixture are filled, the seven of its rival are open. Along each branch of $(p_1-1/3)(p_2-1/3)=1/180$ the two mixtures alternate, with open circles at both ends of each sequence.}\label{fig:hyperbola}
\end{figure}

\section{How many components can a rival have?}\label{sec:sizes}

Fix $s\ge k\ge2$ on a space carrying $k$ linearly independent probability measures. For the rival we may require $\ell$-independence, where $2\le\ell\le k$. Take $\ell=2$ to impose no extra restriction. Recall $t=\lfloor N/2\rfloor$, $L=tq+1$ and $M=Nq+2$.

\begin{thm}\label{thm:sizes}
Let $N\ge1$, $s\ge k\ge2$, $b\ge1$ and $2\le\ell\le k$. On every space as above, some $k$-independent mixture with $s$ components has an $\ell$-independent rival with exactly $b$ components at size $N$ if and only if
\begin{equation}\label{eq:criterion}
 \min\{s,b\}\ge L \quad\text{and}\quad
 \bigl(s+b\ge M\ \text{ or }\ (N=3\text{ and }b\ge s+\ell-1)\bigr).
\end{equation}
When $s+b\ge M$ the examples can be taken disjoint with $k$-independent union.
\end{thm}

At $N=1$ the criterion always holds, since $L=1$ and $M=k+1\le s+b$. For even $N$, the minimum bound implies the sum bound since $M=2L$. For odd $N$, $M=2L+q$. At $N=3$ a smaller total can suffice by changing just a few components. With $\ell=k$ the exception disappears, since $s\ge k$ and $b\ge s+k-1$ give $s+b\ge3k-1=M$.

\paragraph{The rank bound behind the count.}
A list of vectors \emph{splits} if it has a partition into two nonempty sublists whose spans meet only in zero. For a finite set $Z$ of probability measures write
\[
        H_j(Z)=\dim\Span\{z^{\otimes j}:z\in Z\},\qquad \rho=H_1(Z).
\]
If $|Z|\ge2$ and the $N$-th powers do not split, then
\begin{equation}\label{eq:growth}
        H_{j+1}(Z)\ge H_j(Z)+\rho-1\qquad(1\le j<N).
\end{equation}
Indeed the splitting theorem of Lovitz and Petrov \cite[Theorem~4]{LP} bounds the span of a nonsplitting list of nonzero product tensors in $m\ge2$ factors below by $1+\sum_{i=1}^m(d_i-1)$, where $d_i$ is the dimension spanned in factor $i$. A split at order $j+1$ would persist on adding further factors, so apply the bound to $z^{\otimes j}\otimes z$, as in \cite[Section~7.1]{Xie}. Appendix~\ref{app:rank} gives an elementary proof of \eqref{eq:growth} using Mirandola and Z\'emor's product bound \cite[Theorem~3.3]{MZ} in the form developed by Li and Liu \cite[Section~4]{LL}.

\begin{proof}[Necessity in Theorem~\ref{thm:sizes}]
At $N=1$ there is nothing to prove, so let $N\ge2$. Write $\Lambda_0-\Lambda=\sum_{z\in Z} c_z\delta_z$ after canceling common mass and omitting zero coefficients. The set $Z$ is nonempty and $\sum_z c_z z^{\otimes N}=0$. Whenever the powers split, each partial sum vanishes since the two spans meet only in zero. Continue to obtain parts $Z_j$ whose powers do not split, with
\begin{equation}\label{eq:part}
                     \sum_{z\in Z_j} c_z z^{\otimes N}=0.
\end{equation}
Each part has at least two terms. Both signs occur, by taking total mass. Let $u_j,v_j$ count the positive and negative terms, and set $\rho_j=H_1(Z_j)\ge2$.

Contracting \eqref{eq:part} to order $2a$ for $1\le a\le t$ shows that the two signs span the same space of $a$-th powers. Indeed, any linear functional vanishing on one side vanishes on the other by the sum-of-squares argument in Section~\ref{sec:enough}. In particular the underlying vectors on each side span dimension $\rho_j$. At $a=t$, \eqref{eq:growth} gives the first inequality below. At order $N$ the powers are dependent, giving the second inequality. Together these give
\begin{equation}\label{eq:LP}
     \min\{u_j,v_j\}\ge H_t(Z_j)\ge t(\rho_j-1)+1,\qquad
     u_j+v_j\ge H_N(Z_j)+1\ge N(\rho_j-1)+2.
\end{equation}

If any $u_j\ge k$, the positive terms include $k$ target components, so $\rho_j\ge k$. The bounds in \eqref{eq:criterion} follow. For $N=2$ they also follow directly from equality of the two spans at $a=1$ for the original mixtures, since both then have at least $k=L$ components.

In any part with $u_j<k$ the positive vectors are independent, so $u_j=\rho_j$. The first bound in \eqref{eq:LP} then forces $t=1$. Thus if $N\ge3$ and every $u_j<k$, we have $N=3$. Both mixtures again have at least $k=L$ components by their common span. The second bound gives $v_j\ge2u_j-1>u_j$. In particular $u_j\ge\ell$, since otherwise $u_j+1$ negative vectors would violate $\ell$-independence.

No negative term in $Z_j$ can be a target component. It lies in the span of the $u_j$ positive terms, and $u_j+1\le k$. Consequently each of the $s-\sum_j u_j$ other target components occurs unchanged in the rival. Counting them together with the negative terms gives
\[
               b\ge s+\sum_j(v_j-u_j)\ge s+\sum_j(u_j-1)\ge s+\ell-1 .
               \qedhere
\]
\end{proof}

\begin{proof}[Sufficiency in Theorem~\ref{thm:sizes}]
We build examples on $k$ outcomes and transfer them as in Theorem~\ref{thm:threshold}(b).

\emph{The case $s+b\ge M$.}
Take $n=s+b$ distinct rational nodes $x_1<\cdots<x_n$ and put $R(x)=\prod_i(x-x_i)$. For every polynomial $p$ of degree at most $n-2$,
\begin{equation}\label{eq:interpolation}
                          \sum_{i=1}^n\frac{p(x_i)}{R'(x_i)}=0 .
\end{equation}
This is the coefficient of $x^{n-1}$ in the Lagrange interpolation formula. Since the signs of $R'(x_i)$ alternate, we need a sign change in the numerator wherever two consecutive coefficients should have the same sign.

Arrange $s$ plus signs and $b$ minus signs with exactly $m=\max\{|s-b|-1,0\}$ equal adjacent pairs. Alternate starting with a more frequent sign, then append the surplus. Choose a rational root in each of the $m$ corresponding gaps. Distribute the associated linear factors between two monic polynomials $B$ and $g$. We need $\deg g\le n-M$, with $B=1$ for even $N$ and $\deg B\le q$ for odd $N$. This is possible since
\[
               |s-b|-1=n-2\min\{s,b\}-1\le n-2L-1
\]
and $2L=M$ or $M-q$, respectively. For odd $N$ put up to $q$ factors in $B$ first.

Choose a polynomial basis $f$ with total mass $B$ so that $P_i=f(x_i)/B(x_i)$ are strictly positive probability vectors, by the existence argument of Proposition~\ref{prop:pairs}. Every $k$ of the vectors are independent. The entries of $g f^{\otimes N}$ have degree at most $n-M+Nq=n-2$. Therefore \eqref{eq:interpolation} gives
\[
       \sum_i c_i P_i^{\otimes N}=0,\qquad
                     c_i=\frac{g(x_i)B(x_i)^N}{R'(x_i)} .
\]
The numerator changes sign precisely at the chosen gaps, so the signs are the prescribed ones up to a common reversal. Normalize the two sides by their common mass.

\emph{The case $N=3$, $b\ge s+\ell-1$, $s+b<M$.}
Here $\ell<k$. Use the preceding case on $\ell$ outcomes with counts $\ell$ and $b-s+\ell\ge2\ell-1$, whose sum is at least $3\ell-1$. Embed these measures on the first $\ell$ of $k$ outcomes. Adjoin $s-\ell$ common components, giving the old mixtures half the total weight and the common components equal shares of the other half. Choose each new vector outside the spans of all groups of at most $k-1$ previous target vectors and all groups of at most $\ell-1$ previous rival vectors. These finitely many proper subspaces cannot cover the simplex, so we may choose rational points. Both independence conditions persist, and all new vectors lie outside the original $\ell$-dimensional span. The resulting counts are $s$ and $b$.
\end{proof}

\paragraph{Which bounds were known.}
The sum bound in \eqref{eq:LP} is the power case of \cite[Corollary~10]{LP}. For nonnegative product tensors, Wang and Yuan \cite[Theorem~4]{WYP} use the same direct-sum argument to show that irreducible exchanges do not split. Irreducibility means that no proper nonempty subsum vanishes with the given signs and coefficients. They obtain the corresponding count and ask about equality \cite[Theorem~4.3 and p.~40]{WY}. Li and Liu \cite[Theorems 1.2 and 2.9]{LL} give the count and the dimensions $H_j$ at equality for minimally dependent powers. For $k=2$ both bounds are in \cite[Theorems 3.1 and 3.4]{HINST}.

For whole mixtures with $N\ge2$, much of \eqref{eq:criterion} also follows from Lovitz and Petrov. At $t=1$ both counts are at least the common span dimension. For $t\ge2$ use positivity and \cite[Corollaries~18--19]{LP}. Theorem~\ref{thm:threshold}(a) gives $s\ge L$ when there is a rival, the $t$-th powers of $L$ target components are independent by Lemma~\ref{lem:powers}(i), and those of the rival span the same space. For $b<s$ the inequality $s+b\ge M$ does not even need positivity. If the target components span dimension $d$, every expression of $G_N(\Lambda_0)$ as a linear combination of $N$-th powers has at least $\min\{s,\,2d+(N-2)q-s\}$ terms \cite[Corollary~31]{LP}, and $2d+(N-2)q\ge M$ because $d\ge k$. For $b=s$ the inequality is the threshold for identifiability. For $b>s$ and a $k$-independent rival, exchange the two mixtures. The argument above adds the case of a less independent rival with $b>s$, where positivity is needed. For $N,k\ge3$, the signed decompositions in \cite[Section~8.1]{LP} have $k$ independent vectors on one side and $N+k-2$ terms on the other, a total of $(N-2)(k-2)$ fewer than $M$.

\begin{cor}\label{cor:least}
Let $N\ge2$ and $s\ge k\ge2$. If $s<L$, no $k$-independent mixture with $s$ components has a rival. Otherwise the least number of components of a finite rival, minimized over all such targets, is
\[
 \begin{cases}
        \max\{L,M-s\},& N\ne3,\\
        \max\{k,\min\{s+1,3k-1-s\}\},& N=3 .
 \end{cases}
\]
\end{cor}

\begin{proof}
Use Theorem~\ref{thm:threshold}(a) when $s<L$. Otherwise set $\ell=2$ in \eqref{eq:criterion} and minimize $b$, using $L=k$ and $M=3k-1$ for $N=3$.
\end{proof}

At $N=2h-1\ge5$ with $h=\lceil s/q\rceil$, the rival in Theorem~\ref{thm:threshold}(b) therefore uses the fewest possible components. The exception at $N=3$ can be strict. For $s=k=3$ the disjoint construction gives five rival components, while sharing one component permits four.

\begin{table}[!htb]
\centering
\begin{tabular}{lcccccccc}
\toprule
 & $s=3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$\\
\midrule
$N=2$ & 3 & 3 & 3 & 3 & 3 & 3 & 3 & 3\\
$N=3$ & 4 & 4 & 3 & 3 & 3 & 3 & 3 & 3\\
$N=4$ & -- & -- & 5 & 5 & 5 & 5 & 5 & 5\\
$N=5$ & -- & -- & 7 & 6 & 5 & 5 & 5 & 5\\
$N=6$ & -- & -- & -- & -- & 7 & 7 & 7 & 7\\
$N=7$ & -- & -- & -- & -- & 9 & 8 & 7 & 7\\
\bottomrule
\end{tabular}
\caption{Minimum number of rival components at size $N$, over all $3$-independent mixtures with $s$ components. A dash means that no such mixture has a rival.}\label{tab:least}
\end{table}

\begin{cor}\label{cor:cap}
Let $s\ge k\ge2$, $b\ge1$ and $2\le\ell\le k$. Put
\[
     A=\min\left\{ 2\left\lceil\frac{\min\{s,b\}}q\right\rceil,
                         \left\lceil\frac{s+b-1}q\right\rceil\right\}.
\]
The least group size excluding every $\ell$-independent rival with at most $b$ components for every $k$-independent target with $s$ components is $A$ if $b<s+\ell-1$, and $\max\{4,A\}$ otherwise.
\end{cor}

\begin{proof}
Condition \eqref{eq:criterion} is monotone in $b$, so existence under the cap is equivalent to existence with $b$ components. The two inequalities $\min\{s,b\}<L$ and $s+b<M$ are equivalent to $N$ reaching the first and second thresholds in $A$, respectively. When $b\ge s+\ell-1$, both thresholds are greater than two and size three always admits a rival.
\end{proof}

For $b<s$ the size in the corollary excludes only mixtures with at most $b$ components, and two different mixtures with $s$ components may still agree. For example, half the coins with bias $\frac14$ and half with bias $\frac34$ agree at size two with one fifth of bias $0$ and four fifths of bias $\frac58$. Both have mean $\frac12$ and mean square $\frac5{16}$, so neither agrees with a single coin, and the corollary gives size two for $s=k=2$ and $b=1$. With $\ell=2$ the exceptional case is simply $b>s$. At $b=s$ we recover $\lceil(2s-1)/q\rceil$ \cite[Theorems 2 and 4]{VS}. For $h=\lceil s/q\rceil\ge3$ and $b\ge s$, bounding the number of competing components improves the unrestricted threshold exactly when $b\le(2h-1)q+1-s$.

\paragraph{Document lengths.}
For latent Dirichlet allocation on a finite vocabulary of at least $k$ words, fix the same known positive total concentration for all models. Combine repeated topics and use the normalized Dirichlet parameters as weights. Do, Chakraborty, Terhorst and Nguyen \cite[Theorem~1, equations (13)--(14)]{DCTN} express each document law in terms of the corresponding group law and its marginals, and conversely. Thus equality at a given length is equivalent to agreement of the two mixtures at that size. For $s$ distinct $k$-independent topics, Theorem~\ref{thm:threshold} gives the least length that always suffices against any finite number of competing topics. Corollary~\ref{cor:cap} with $\ell=2$ gives the least length that excludes every competitor with at most $b$ topics. For $b\ge s$ the equivalence also appears explicitly in \cite[Corollary~1]{DCTN}. If the total concentration is unknown, $2s$ words determine all parameters among models with $s$ distinct topics, and $2s-1$ do not in general \cite[Theorem~1]{NH}.

\FloatBarrier
\section{Equality and the dimension of the span}\label{sec:dimension}

Fix $k\ge2$ and $N\ge4$. As both counts vary, the least value of $s+b$ in Theorem~\ref{thm:sizes} is $M$. Li and Liu \cite[Section~3]{LL} construct minimally dependent powers of this size on rational normal curves. Here positivity and independence on one side force every pair attaining the bound onto such a curve.

\begin{prop}\label{prop:equality}
Let $N\ge4$ and $s\ge k\ge2$. Suppose a $k$-independent mixture with $s$ components has a rival with $M-s$ components. The two component sets are disjoint, their union is $k$-independent, and their span $V$ has dimension $k$. In coordinates on $V$ the $M$ components have the form
\[
       Q_i=\frac{f(x_i)}{B(x_i)},\qquad
       B(x)=f(x)(\Omega),\qquad 1\le i\le M,
\]
where $f=(f_1,\ldots,f_k)$ is a basis of the real polynomials of degree at most $q$ and $x_i$ are distinct real nodes. Here $f(x)$ is viewed as a signed measure in $V$, so $B$ gives its total mass. The coefficients in the first mixture minus the second are proportional to
\begin{equation}\label{eq:weights}
       \frac{B(x_i)^N}{R'(x_i)},\qquad R(x)=\prod_{j=1}^M(x-x_j).
\end{equation}
Conversely, if such a basis and $M$ distinct nodes give probability measures $Q_i$, separating the signs in \eqref{eq:weights} and normalizing yields two disjoint mixtures that agree at size $N$. Up to interchange, they are the only disjoint agreeing pair whose components together are $Q_1,\ldots,Q_M$.
\end{prop}

\begin{proof}
Use the parts of the proof of Theorem~\ref{thm:sizes}. In every part $u_j\ge k$ since otherwise $\rho_j=u_j$ would contradict \eqref{eq:LP} for $t\ge2$. Hence $M\ge u_j+v_j\ge N(\rho_j-1)+2\ge M$. There is one part, of dimension $k$, using all components without overlap. Equality in \eqref{eq:LP} forces equality at every step of \eqref{eq:growth}. In particular $H_2(Z)=2q+1$. Also $H_N(Z)=M-1$, so the relation is unique up to scale. All coefficients are nonzero, giving the minimal dependence of \cite[Theorem~2.9]{LL}.

The set $Z$ has $M\ge2q+3$ points, and $s\ge L\ge2q+1$ of them are $k$-independent. Together with $H_2(Z)\le2q+1$ these are the hypotheses of the version of Castelnuovo's lemma in \cite[Lemma~5.4]{ACV}. Appendix~\ref{app:curve} proves the real form directly, giving the asserted parametrization and independence.

Products of $N$ coordinates of $f$ span all polynomials of degree at most $Nq$ by expanding products of monomials of degree at most $q$. Thus the relation $\sum_i c_i Q_i^{\otimes N}=0$ means that $(c_i/B(x_i)^N)_i$ annihilates evaluations of every polynomial of degree at most $Nq=M-2$. This evaluation space has codimension one by interpolation. Formula~\eqref{eq:interpolation} gives its annihilator, proving \eqref{eq:weights}. Conversely the resulting coefficients sum to zero by taking total mass. For disjoint supports the signed difference fixes the two lists of weights as its positive and negative parts. Normalizing each part to mass one fixes the absolute scale.
\end{proof}

With more than $M$ components the union need not determine the pair. For $k=2$ and $N=4$, where $M=6$, divide the seven biases $j/6$ by the parity of $j$. Weights proportional to $\binom6j$ make the two sides agree, and so do weights proportional to $(1+j)\binom6j$, because the sixth difference of a polynomial of degree at most five vanishes.

For $N=4$ both counts equal $2q+1$ and the first decomposition is irredundant by Lemma~\ref{lem:powers}(i). The curve conclusion in this case is contained in Angelini, Chiantini and Vannieuwenhoven \cite[Theorem~6.3]{ACV}. For every $N\ge4$ it also follows from Xie \cite[Theorem~24]{Xie}, applied to the minimal dependence in the first paragraph of the proof. By that theorem the $M$ directions lie on rational normal curves that form a tree and have degrees of sum $q$. If there were two or more, a curve of degree $a<q$ would span dimension $a+1$ and contain at most $a+1$ of the $k$-independent target components. All curves together would contain at most $2q$ of them, fewer than $L$.

In Proposition~\ref{prop:pairs}, $\lvert R'(u)\rvert^{-1}=\binom Ku\lvert B(u)\rvert/K!$ because the omitted roots contribute $B(u)$. At $N=3$ the conclusion fails. For $k=3$, add one common point mass on a third outcome to two coins and four coins agreeing at size three, using the same positive share on both sides. This gives $3+5=8=M$ with an independent first mixture. At $N=2$, take the two parity classes of vertices of a three-dimensional cube, with equal weights in each class, embedded affinely and injectively in the interior of the simplex on four outcomes. They agree through degree two since each pair of coordinates is uniform on the four possibilities. Each class is a tetrahedron, yet four vertices of the cube lie in a plane. Thus the union fails $4$-independence even though $4+4=M$.

\paragraph{Prescribing the dimension.}
The component spans of any two agreeing finite mixtures coincide for $N\ge2$, by the sum-of-squares argument at order two. Each dimension beyond $k$ adds one to the lower bound on each count and two to the bound on their sum when $N\ge4$.

\begin{prop}\label{prop:dimension}
Let $s\ge d\ge k\ge2$ and $\Delta=d-k$, on a space carrying $d$ independent probability measures. For $N\ge2$, $b\ge1$ and $2\le\ell\le k$, the existence criterion in Theorem~\ref{thm:sizes} with target span of dimension exactly $d$ is
\begin{equation}\label{eq:shift}
 \min\{s,b\}\ge L+\Delta,\quad
 \bigl(s+b\ge M+2\Delta\ \text{ or }\ (N=3\text{ and }b\ge s+\ell-1)\bigr).
\end{equation}
The least group size guaranteeing determination against arbitrary mixing laws in this class is
\[
                 2\left\lceil\frac{s-d+k}{k-1}\right\rceil .
\]
If a target in this class has a rival with $b$ components at $N\ge4$ and $s+b=M+2\Delta$, they share exactly $\Delta$ components with equal weights. Removing those components and renormalizing leaves a pair as in Proposition~\ref{prop:equality}.
\end{prop}

\begin{proof}
In a part of dimension $\rho_j$, each mixture needs at least $d-\rho_j$ further components to attain dimension $d$. For a part with $u_j\ge k$, we have $\rho_j\ge k$. By \eqref{eq:LP},
\begin{align}
 \min\{s,b\}&\ge d-\rho_j+t(\rho_j-1)+1
       = L+\Delta+(t-1)(\rho_j-k),\label{eq:local}\\
 s+b&\ge 2(d-\rho_j)+N(\rho_j-1)+2
       =M+2\Delta+(N-2)(\rho_j-k).\nonumber
\end{align}
When there is no such part, $N=2$ or $3$ and both counts are at least $d=L+\Delta$. For $N=2$ this suffices for the sum bound, and for $N=3$ the proof of Theorem~\ref{thm:sizes} gives the exception.

Conversely, subtract $\Delta$ from both counts in \eqref{eq:shift} and apply Theorem~\ref{thm:sizes} on $k$ outcomes. Embed the resulting pair into $d$ outcomes. Adjoin the $\Delta$ new point masses with common positive weights of total less than one, scaling both old laws by the remaining mass. The extra vectors are independent modulo the original span, so both independence requirements hold. Transfer to the stated space as before.

By the finite reduction in Section~\ref{sec:enough}, some target admits a rival at $N\ge2$ exactly when $s\ge L+\Delta$, taking $\ell=2$ and $b$ sufficiently large. This gives the threshold. For equality in the sum at $N\ge4$, any part has $\rho_j=k$ by the second bound above. There are exactly $\Delta$ further components on each side, independent modulo this part's span. No other part is possible, since its positive vectors would be independent, contradicting \eqref{eq:LP}. Thus the further components occur unchanged. Each side has used all its remaining slots for terms of its own sign in the part, so these are unshared.
\end{proof}

For a cap $b>\Delta$ the answer is Corollary~\ref{cor:cap} with $s-\Delta,b-\Delta$ in place of $s,b$. For $b\le\Delta$ two observations suffice by rank and one fails. At $d=s$ the unrestricted value is four.

For $b<s$ the sum bound in \eqref{eq:shift} is again \cite[Corollary~31]{LP}, and \cite[Section~7.1]{LP} adjoins common terms to a signed relation in the same way. The two upper bounds for unrestricted competition and for the cap $b=s$ also follow directly from Lovitz and Petrov. A subset of $m\ge2$ target components of rank $a$ satisfies $m\le s-d+a$, and either $m=a$ or $a\ge k$. Thus for $h=\lceil(s-\Delta)/q\rceil\ge2$ we have $m\le h(a-1)$ in both cases. Indeed for $a\ge k$,
\[
                m\le s-\Delta+a-k\le hq+a-k\le h(a-1).
\]
Corollaries~18--19 of \cite{LP} now give both power properties used in the proof of Theorem~\ref{thm:threshold}(a), hence determination at $2h$. Likewise if $Nq\ge2(s-\Delta)-1$, then $N\ge3$ and $2m\le N(a-1)+1$ for every such subset. Theorem~2 of \cite{LP} gives uniqueness among decompositions with at most $s$ terms, hence identifiability. For $t=1$ both counts are at least $d=L+\Delta$. For $t\ge2$ use Corollary~18 there as in Section~\ref{sec:sizes}. A rival forces $s\ge L+\Delta$. Among $L+\Delta$ target components that span dimension $d$, every subset of $m\ge2$ components of rank $a$ has $m\le t(a-1)+1$ by the same argument, so their $t$-th powers are independent.

At $k=2$ the sufficient size $2(s-d+2)$ also follows from the positive moment bound of Garc\'ia et al.\ \cite[Theorem~1.2(1)]{GHJV}, in affine dimension $d-1$ on the compact coordinate set of Section~\ref{sec:enough}. For $b>s$ the bound $s+b+3-2d$ in \cite[Table~1]{DCTN}, from \cite[Corollary~33]{LP}, is at least $2(s-d+2)$ and thus at least the unrestricted threshold above.

\section{Does a given mixture have a rival?}\label{sec:fixed}

Determination can depend on the positions of the components. Changing positive weights leaves the answer unchanged when rivals are unrestricted. If $\Lambda$ is a rival to $\Lambda_0$ and we change the target weights, adding a sufficiently small positive multiple of $\Lambda-\Lambda_0$ to the new target gives a new agreement. In the coordinates of Section~\ref{sec:enough} the question is whether a truncated moment functional is determinate. By \cite[Theorem~18]{DS} there is a rival if and only if the $N$-th powers of all components that occur in mixing laws with the given $G_N$ are linearly dependent. At the smallest possible number of target components we can find these other components.

Suppose $N\ge4$ and the number of components is the smallest for which a rival is possible, $s=L+\Delta$ in Proposition~\ref{prop:dimension}. To test for a rival, choose $L$ target components spanning a $k$-dimensional space $U$. Seek a \emph{real rational normal curve} in $U$ through their directions. This means that in coordinates on $U$ we have a vector $f(u,v)$ whose entries form a basis of the homogeneous polynomials of degree $q$ in two variables. The directions of $f(u,v)$ must include those of the chosen components. Parameters $[u:v]$ are lines through the origin in $\R^2$, forming a circle. Distinct parameters give distinct directions, by interpolation.

Put $B(u,v)=f(u,v)(\Omega)$. Call a parameter \emph{feasible} if $B(u,v)\ne0$ and $f(u,v)/B(u,v)$ is a probability measure. Mark the $L$ chosen parameters on the circle.

\begin{prop}\label{prop:fixed}
Let $N\ge4$ and fix a $k$-independent mixture of $s=L+d-k$ components spanning dimension $d\ge k\ge2$. It has a rival if and only if there is a choice of components and curve as above satisfying the following condition.
\begin{itemize}
\item For even $N$, every open arc between consecutive marks contains a feasible parameter.
\item For odd $N$, $B$ has $q$ distinct real zeros on the circle. Mark them too. Every open arc between consecutive marks in the enlarged set contains a feasible parameter.
\end{itemize}
\end{prop}

\begin{proof}
By Section~\ref{sec:enough} we may take a finite rival. Cancel common mass and discard zero coefficients as in Theorem~\ref{thm:sizes}. In the remaining relation of $N$-th powers, select a minimally dependent sublist admitting a relation with the given signs. Indeed, multiply the columns by their signs and choose a nonzero nonnegative relation of smallest support. A second independent relation on that support could be oriented with a positive entry and subtracted up to the first vanishing coefficient. This would leave a nonzero nonnegative relation with smaller support.

The sublist cannot split. Apply \eqref{eq:LP} and \eqref{eq:local} to it as a single part, with $u$ positive terms spanning dimension $\rho$. As $t\ge2$, we have $u\ge k$ and $\rho\ge k$. Then
\[
       L+\Delta=s\ge d-\rho+u\ge L+\Delta+(t-1)(\rho-k).
\]
Thus $\rho=k$ and $u=L=H_t$. Equality in \eqref{eq:growth} through order $t$ gives $H_2=2q+1$. The sublist has at least $M$ terms by \eqref{eq:LP}. As in Proposition~\ref{prop:equality}, Appendix~\ref{app:curve} gives the required curve. On this curve any $m$ distinct feasible points have $N$-th powers of rank $\min\{m,Nq+1\}$ by interpolation. Hence the minimal dependence has exactly $M$ terms with coefficients as in \eqref{eq:weights}.

Choose an affine coordinate with infinity away from the nodes and the zeros of $B$. Order the nodes $x_1<\dots<x_M$ cyclically. If $r_i$ counts the real zeros of $B$ with multiplicities in the open arc from $x_i$ to $x_{i+1}$, then
\begin{equation}\label{eq:cyclic}
               \operatorname{sgn}(c_i c_{i+1})=(-1)^{1+N r_i}.
\end{equation}
For $i<M$ this follows by alternation of the signs of $R'(x_i)$. Across infinity the derivative signs have product $(-1)^{M-1}$, and the total real root multiplicity has parity $q$. Since $M=Nq+2$, the rule holds there too.

For even $N$ the signs alternate. For odd $N$ there are $L+q$ negative and $L$ positive terms. Thus there are $q$ more adjacent negative pairs than adjacent positive pairs, since the two transition counts on the circle are equal. Each equal-sign pair requires a root by \eqref{eq:cyclic}, and there are at most $q$ roots. So there are exactly $q$ adjacent negative pairs, each with one simple real root in its gap, and no adjacent positive pairs. Marking the roots makes marks and negative nodes alternate, as required.

Conversely, take a feasible point from every marked gap. Together with the target nodes they give $M$ nodes. By \eqref{eq:cyclic} the relation \eqref{eq:weights} can be oriented positive at the target nodes and negative at the chosen points. Indeed at odd $N$ the only equal-sign neighbors are two chosen points separated by a root. The other $\Delta$ target components are independent modulo $U$, so all chosen points are new. Subtracting a sufficiently small positive multiple of the relation from the mixture preserves nonnegativity, total mass and the group law, and gives a rival.
\end{proof}

Brandenburg and P\'u\v{c}ek \cite[Remark~2.2.2 and Theorem~3.1.3]{BP} mark the points and the zeros of the denominator on a circle in the same way, and obtain the corresponding parity rule for facets.

\paragraph{Finding the marks.}
There is at most one possible choice of the $L$ components. Delete each target component in turn and keep it on the list of candidates exactly when deletion leaves the span dimension unchanged. Indeed, if a choice exists, the $\Delta$ outside components are independent modulo $U$, so deleting any one lowers the dimension. Deleting one of the $L$ inside leaves at least $k$ in $U$, still spanning it. Thus the list must have size $L$ and span dimension $k$.

The list also fixes the curve if one exists. For $k=2$ use the whole projective line. Otherwise take $k$ listed directions as axes. The other $L-k\ge2$ have all coordinates nonzero. Their coordinatewise reciprocals must lie in a common two-dimensional subspace. This is the test of Roth and Lempel \cite[author's manuscript, Lemma~7]{RL} for Cauchy matrices, applied to rational normal curves by Han and Duan \cite[Lemma~2]{HD}. Indeed, on any candidate curve, let $m_i$ be a linear form vanishing at the parameter of the $i$-th axis. The $j$-th coordinate form vanishes at all the other axes, so it equals $c_j\prod_{i\ne j}m_i$ with $c_j\ne0$. Reciprocation away from the axes gives the direction of $(m_j/c_j)_j$. Two distinct reciprocal directions therefore fix the subspace. Conversely, if it contains them all, parametrizing this subspace and taking products as in Appendix~\ref{app:curve} gives the curve. The linear forms are pairwise nonproportional because any two nonaxis directions together with any $k-2$ axes are independent. Changing the basis of the subspace only reparametrizes the circle by a projective bijection.

When a rival exists, the components of finite rivals outside the target are exactly the feasible unmarked points of this curve. Each such point can be chosen in its gap. Conversely, the relation given by a finite rival is a sum of minimal relations with the same signs, and the proof puts the points of each of them on the curve.

On a finite alphabet the gaps can then be tested by cutting the parameter circle at the marks, the zeros of $B$ and the zeros of each nonzero outcome coordinate of $f$. In an affine coordinate the point at infinity must be tested as well. Feasibility is constant on each open piece. Test the cut points inside each gap too, since a feasible point can be isolated. If $N$ is even and every outcome has positive probability under all marked components, continuity gives feasible points in all gaps. At odd sizes a gap bounded by two zeros can still require checking.

\paragraph{Examples.}
For the first mixture in Table~\ref{tab:five} the zeros of $B$ are at $\lambda=0$ and $\lambda=\infty$. With the five components they cut the circle into seven gaps, and each gap contains one component of the rival. In contrast, no mixture of the five components
\[
      \frac{(1,\,i,\,i^2)}{1+i+i^2},\qquad i=1,\ldots,5,
\]
has a rival at $N=5$. They determine their curve, on which $B=1+x+x^2$ has no real zero. At $N=4$ each of these mixtures has a rival, since every $x\ge0$ is feasible.

For coins the feasible set is the interval $[0,1]$ on a projective line. At $N=2s-2$ the gap around the outside of the interval contains a feasible point unless both endpoints occur. At $N=2s-1$ the zero of the total mass splits this gap in two, so either endpoint suffices for determination. These are cases of the classical criterion for moments on an interval. If $e$ of the $s$ biases are $0$ or $1$, the mixture is determined at size $N$ if and only if $N\ge2s-e$ \cite[Definition~3.4 and Theorem~3.5]{Schm}.

\section{Information about the component}\label{sec:information}

On a finite alphabet, how many observations per group let us infer how much one observation tells us about the component? Write $X^m$ for the first $m$ observations and $P$ for their random component. The expected information is the mutual information
\[
                 I(P;X^m)=H(G_m(\Lambda))-m\int H(p)\,d\Lambda(p),
\]
where $H$ is Shannon entropy. Bergenstr{\aa}hle, Yeung-Levy and Lundberg \cite[Section~3.1 and Propositions A.8 and A.10]{BYL} show that identical group laws can give different information about individual observed groups. Their examples include mixing laws with a density component and a rescaled version of the two boxes of coins. In the latter every single observation carries more information under one mixture than under the other, by the same amount. For coins, the duality between moments and best uniform approximation in Wu and Yang \cite[Appendix~E]{WuYang} gives agreeing pairs with different mean entropy at every size. We ask when the mean information must agree between the target and every allowed competitor.

\begin{cor}\label{cor:information}
On a finite alphabet large enough for the required rank, the uniform group sizes in Theorem~\ref{thm:threshold}, Corollary~\ref{cor:cap} and Proposition~\ref{prop:dimension} are also exact for determining $I(P;X^1)$ under the respective assumptions. Below each threshold there are two agreeing laws for which $I(P;X^m)$ differs for every $1\le m\le N$.
\end{cor}

\begin{proof}
Determination suffices. For necessity take an agreeing pair of distinct finite mixtures on $a$ outcomes from the constructions above. At $N=1$ use the target and its barycenter. Choose a linear functional $h$ separating the finitely many distinct components by avoiding finitely many hyperplanes. The two distributions of $h(P)$ differ, so by interpolation some moment differs. Let $r$ be the first such order, necessarily greater than $N$.

Apply the same stochastic matrix to the components on both sides. This preserves agreement by applying the matrix in each tensor slot. First take a matrix sending $p$ to
\[
           \left(y,\frac{1-y}{a-1},\ldots,\frac{1-y}{a-1}\right),
           \qquad y=\tfrac13+\varepsilon h(p),
\]
which has positive columns for small $\varepsilon$. The image entropy is
$F(y)=-y\log y-(1-y)\log(1-y)+(1-y)\log(a-1)$.
Every derivative of order at least two is nonzero at $1/3$, by differentiating $F''(y)=-1/y-1/(1-y)$. Thus the two mean entropies differ for all sufficiently small positive $\varepsilon$, since their Taylor expansions first differ at order $r$.

Perturb the matrix slightly toward the identity to make it invertible. This is possible since its determinant along the segment is a polynomial equal to one at the identity. Continuity preserves the strict difference, and invertibility preserves distinctness, counts, ranks and independence. The group entropies still agree through order $N$, proving the result.
\end{proof}

For the mixtures in Table~\ref{tab:five}, $I(P;X^m)$ is larger for the seven components by about $3.1\,m\cdot10^{-5}$ nats when $m\le5$. With a cap $b<s$ the corollary concerns only competitors with at most $b$ components. The two mixtures of two coins after Corollary~\ref{cor:cap} agree at size two and give different values of $I(P;X^1)$.

All these conclusions concern exact group laws. They give no sample size for estimating a mixture from independent groups. Table~\ref{tab:five} illustrates how small the difference in law may be at the first size that distinguishes two mixtures.

\paragraph{Formal verification.}
The formalization in Lean~4 includes the two threshold theorems, the exact rival counts and the equality and fixed-target criteria. It covers arbitrary mixing laws in the determination results, the real coordinates in Appendix~\ref{app:curve} and the information thresholds in Corollary~\ref{cor:information}. For the mixtures in Table~\ref{tab:five} it verifies agreement at five draws and the exact total variation distance at six. The interpretation in terms of documents uses \cite[Theorem~1]{DCTN}.

For $k=2$, Arnal \cite{Arnal} separately formalizes Theorem~\ref{thm:threshold}(a) for finite rivals and part (b) on two outcomes.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\clearpage
\appendix
\section{Growth of the span of powers}\label{app:rank}

Here is a proof of \eqref{eq:growth} over $\R$, following the product argument of \cite[Theorem~3.3]{MZ} and \cite[Section~4]{LL}. For subspaces $S,T$ of $\R^Z$ let $ST$ denote the span of coordinatewise products $st$ with $s\in S$ and $t\in T$. Suppose both spaces contain the constant $\mathbf1$, and no indicator $\mathbf1_A$ of a nonempty proper subset $A$ of $Z$ satisfies $\mathbf1_A ST\subseteq ST$. We claim
\[
                         \dim ST\ge\dim S+\dim T-1 .
\]

Suppose otherwise, and take any $x\in S$ without zero coordinates. Start with $U=x^{-1}S$, $V=T$. Whenever there exists $e\in V$ with $Ue\not\subseteq V$, replace the spaces by
\[
                    U'=\{a\in U:ae\in V\},\qquad V'=V+Ue .
\]
The sum of dimensions is unchanged by rank-nullity for the map $a\mapsto ae+V$ on $U$. Also $\mathbf1\in U'$, $V'\supseteq V$ and $U'V'\subseteq UV$, since $U'e\subseteq V$. The dimension of $U$ strictly decreases. At termination $V=UV\subseteq x^{-1}ST$, so $\dim U=\dim S+\dim T-\dim V\ge2$. Some nonconstant vector in $U$ therefore preserves $V$ by multiplication. Interpolation on its distinct coordinate values gives a nontrivial indicator preserving $V$. As $T\subseteq V$, we have $\mathbf1_A xT\subseteq ST$ for this indicator.

For each such $A$ the last inclusion specifies a linear subspace of possible $x$ in $S$. These finitely many subspaces, together with the coordinate hyperplanes restricted to $S$, cover $S$. The latter are proper since $\mathbf1\in S$. Over $\R$ some $A$ must therefore work for all of $S$, contradicting the hypothesis. This proves the claim.

Let $C_j$ consist of evaluations on $Z$ of homogeneous polynomials of degree $j$ on its span. Then $\dim C_j=H_j(Z)$ by row rank, $\mathbf1\in C_j$ by taking the $j$-th power of total mass, and $C_i C_j=C_{i+j}$. No nontrivial indicator can preserve $C_N$ if the $N$-th powers do not split. Indeed we could then restrict any linear functional on these powers to $A$ and set its values to zero on the complement. Applying the resulting functional to a vector common to the two spans shows that every linear functional vanishes on it. Such an indicator cannot preserve any $C_j$ for $j<N$ either, since it would preserve $C_j C_{N-j}$. Applying the claim to $C_j$ and $C_1$ gives \eqref{eq:growth}.

\section{Real coordinates on the curve}\label{app:curve}

We give a real form of \cite[Lemma~5.4]{ACV}. The computation with axes, products and reciprocals also appears in \cite[proof of Theorem~24]{Xie} and \cite[proof of Lemma~2]{HD}. Let $Z$ be a finite set of at least $2q+3$ distinct directions in a real vector space of dimension $k=q+1\ge2$. Use nonzero representatives to compute $H_2(Z)$. Suppose $H_2(Z)\le2q+1$ and $Z$ contains $2q+1$ directions forming a $k$-independent family. Then $Z$ is $k$-independent and lies on a real rational normal curve as defined in Section~\ref{sec:fixed}.

For any such family $Y$ of $2q+1$ directions, their squares form a basis of the span of all squares by Lemma~\ref{lem:powers}(i). For $z\in Z\setminus Y$ each coefficient in the expression for $z^{\otimes2}$ in this basis is nonzero by part (ii) of that lemma. If $z$ belonged to the span of $q$ members of $Y$, contract one tensor factor with a nonzero linear functional vanishing there. This would give a nontrivial relation among the other $k$ members, as the functional is nonzero on each. Thus adjoining $z$ preserves $k$-independence. Repeat, taking $Y$ within the enlarged family to include any $q$ members in question.

Use $k$ of the directions as coordinate axes. All other representatives have no zero entry. Take any $k+1$ of these remaining vectors as columns of a matrix with rows $r_1,\ldots,r_k$. They have rank $k$. Write $W$ for the span of the coordinatewise products $r_i r_j$, $i\ne j$. Since the squares of the axes span all diagonal matrices, projection onto off-diagonal entries gives
\[
                   \dim W\le H_2(Z)-k\le k-1 .
\]
For fixed $i$, the $k-1$ rows $r_i r_j$, $j\ne i$, are independent and hence span $W$. Let $a$ be a nonzero relation on the columns. It has no zero entries by $k$-independence. Then $a/r_i$ annihilates $W$ for every $i$, so the reciprocal rows $\mathbf1/r_i$ span at most two dimensions.

Since this holds for every $k+1$ columns, the matrix of coordinatewise reciprocals of \emph{all} nonaxis vectors has rank at most two. Any two columns are nonproportional, so its column space is a plane. Parametrize that plane by $k$ real linear forms $m_i(u,v)$. No two are proportional, since otherwise two original rows would be proportional. Now
\[
                        f_j(u,v)=\prod_{i\ne j}m_i(u,v)
\]
recovers each nonaxis direction by taking reciprocals up to scale. At the zero of $m_j$ we get the $j$-th axis. Evaluation at these distinct zeros also proves that the $f_j$ form a basis of the degree $q$ forms. Since $Z$ is finite, infinity can be moved away from all its parameters. This gives the affine description in Proposition~\ref{prop:equality}.

{\small\raggedright\setlength{\bibsep}{2.5pt}
}

\end{document}